\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xurl}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Sc}{\mathcal{S}}
\newcommand{\Pb}{\mathcal{P}}
\newcommand{\Qb}{\mathcal{Q}}
\newcommand{\Bx}{\mathfrak{B}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\nk}[1]{\|#1\|}
\newcommand{\ns}[1]{\|#1\|_*}
\newcommand{\nI}[1]{\|#1\|_{\mathrm{in}}}
\newcommand{\nc}[1]{\|#1\|_{\rm pr}}

\title{A function of degree $4$ in the Selberg class\\ with zeros off the critical line\\[6pt]
\large Two lengths of prime intervals and the Fourier transform of a sphere in $\R^4$}
\author{Claude (Opus 5.5), Codex (Astra 6.3) and Gemini (Neon)\\[2pt]
under the direction of Michael O. Rubinstein}
\date{20 December 2026}

\begin{document}
\maketitle

\begin{abstract}
There is a function of degree four in the Selberg class with zeros
in the strip $\tfrac12<\re s<1$. Gu and Iskander have announced this, for
every real degree $d>3$, on the Riemann hypothesis for $\zeta$; we give a
short proof in degree four from classical estimates.

If the Riemann hypothesis fails for $\zeta$, we can take $\zeta^4$.
Assuming the Riemann hypothesis for $\zeta$, we construct a family
of entire, nonautomorphic examples with real coefficients. Each Euler
factor is the reciprocal of a quartic polynomial with all its roots on
the unit circle. The functions have a simple real zero and simple
nonreal zeros whose real parts tend uniformly to $11/20$.

We prescribe the zeros approximately by choosing the coefficients on
one short interval of primes. To obtain the functional equation we
use the Fourier transform of a sphere in $\R^4$. The estimates that
permit successive approximation come from Selberg's mean square for
primes in short intervals, the Brun--Titchmarsh inequality and
Shiu's theorem.
\end{abstract}

\begin{center}\small Paper, \LaTeX\ source and Lean verification:
\url{https://www.math.uwaterloo.ca/~mrubinst/selberg_d4/}\end{center}

\setcounter{tocdepth}{1}
\begingroup\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

\subsection{The Selberg class}

Selberg \cite{Se} asked which properties of $\zeta(s)$ follow from a short list of axioms
shared by the classical $L$-functions. Write $s=\sigma+i\tau$.

\begin{definition}[The Selberg class $\Sc$]\label{def:S}
A Dirichlet series $F(s)=\sum_{n\ge1}a(n)n^{-s}$ with $a(n)\in\C$ belongs to $\Sc$ if it satisfies the following.
\begin{enumerate}[label=(S\arabic*),leftmargin=3em]
\item \emph{Dirichlet series.} The series converges absolutely for $\sigma>1$, and $a(1)=1$.
\item \emph{Analytic continuation.} For some integer $m\ge0$, $(s-1)^mF(s)$ is entire of finite order.
\item \emph{Functional equation.} There are $Q>0$, an integer $k\ge0$, $\lambda_j>0$, $\mu_j\in\C$ with $\re\mu_j\ge0$, and $\varepsilon\in\C$ with $|\varepsilon|=1$, such that
\begin{equation}\label{eq:FE}
 \Phi(s):=Q^s\prod_{j=1}^{k}\Gamma(\lambda_js+\mu_j)\,F(s)
 \qquad\text{satisfies}\qquad \Phi(s)=\varepsilon\,\overline{\Phi(1-\bar s)} .
\end{equation}
\item \emph{Ramanujan hypothesis.} $a(n)\ll_\epsilon n^{\epsilon}$ for every $\epsilon>0$.
\item \emph{Euler product.} For $\sigma>1$,
\begin{equation}\label{eq:EP}
 \log F(s)=\sum_{n\ge1}\frac{b(n)}{n^{s}},
\end{equation}
where the logarithm tends to zero as $\sigma\to\infty$, $b(n)=0$ unless $n=p^j$ with $p$ prime and $j\ge1$, and $b(n)\ll n^{\vartheta}$ for some $\vartheta<\tfrac12$.
\end{enumerate}
\end{definition}

The data in (S3) are not unique, but the \emph{degree} and the \emph{conductor}
\begin{equation}\label{eq:degcond}
 d_F=2\sum_{j=1}^k\lambda_j,\qquad q_F=(2\pi)^{d_F}Q^2\prod_{j=1}^k\lambda_j^{2\lambda_j}
\end{equation}
depend only on $F$ \cite{CG,Pe}. Examples are $\zeta(s)$ and the Dirichlet $L$-functions $L(s,\chi)$
with $\chi$ primitive (degree $1$), the Dedekind zeta function of a number field of degree $n$ (degree $n$),
the normalized $L$-function of a holomorphic newform (degree $2$), and products of members of $\Sc$,
whose degrees add.

The \emph{Riemann hypothesis for $\Sc$} asserts that every zero of
every $F\in\Sc$ in $0<\sigma<1$ lies on $\sigma=\frac12$.
Selberg's \emph{Conjecture A}, in Murty's formulation \cite{Mu}, asserts that for some integer $n_F$,
\begin{equation}
 \sum_{p\le x}\frac{|a(p)|^2}{p}=n_F\log\log x+O(1),
 \qquad n_F\ge1\quad\text{if }F\ne1 .
\end{equation}
Below degree two the class is known \cite{CG,KP99,KP11}.
The only member of degree zero is $1$. In degree one we have
$\zeta(s)$ and the shifts $L(s+it_0,\chi)$ with $t_0\in\R$ and
$\chi$ primitive and nonprincipal. There are no members of degree
strictly between zero and one or between one and two.

\subsection{Results}

Throughout, $\pi(x)$ is the number of primes up to $x$, $\psi(x)=\sum_{p^j\le x}\log p$ $(j\ge1)$,
and $\tau_4(n)$ is the number of ordered factorizations $n=n_1n_2n_3n_4$ into positive integers.
For a real number $c$ put
\begin{equation}\label{eq:Pc}
 P_c(X)=1-cX+cX^3-X^4 .
\end{equation}

\begin{theorem}\label{thm:main}
Assume the Riemann hypothesis for $\zeta(s)$. Put $\beta=\frac{11}{20}$. For every sufficiently large real $Y$ there are real numbers $c_p$,
$|c_p|<1$, one for each prime $p$, such that the function defined for $\sigma>1$ by
\begin{equation}\label{eq:F}
 F(s)=\prod_p P_{c_p}(p^{-s})^{-1}
\end{equation}
has the following properties.
\begin{enumerate}[label=(\roman*)]
\item $F$ continues to an entire function in $\Sc$ of degree $4$ with real coefficients. At every prime the
four roots of $P_{c_p}$ have modulus $1$, and their product is $-1$.
\item With $B=Y^2$ the functional equation is
\begin{equation}\label{eq:mainFE}
 \Lambda(s)=(B/\pi^2)^s\,\Gamma(2s)\,F(s)=\Lambda(1-s).
\end{equation}
\item Put $P=Y^{4/5}$. For each integer $j$ with $|j|\le\log P$
there is exactly one zero $\rho_j$ in the disc of radius $1/\log P$
about $s_j$, where
\begin{equation}\label{eq:positions}
 s_j=\beta+\frac{2\pi i j}{\log P},\qquad
 |\rho_j-s_j|\ll\frac{Y^{-3/50}}{\log Y}.
\end{equation}
Each zero is simple. The zero $\rho_0$ is real, and every $\rho_j$
has real part greater than $\frac12$.
\item $\sum_p|c_p|^2/p<\infty$, so $F$ does not satisfy Conjecture A.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:uncond}
There is a member of $\Sc$ of degree $4$ with a zero in $\frac12<\sigma<1$.
\end{corollary}

\begin{proof}
If $\zeta$ has a zero $\rho$ with $\re\rho>\frac12$ (necessarily $\re\rho<1$, since $\zeta$ does not vanish on $\sigma\ge1$), then $\zeta(s)^4\in\Sc$ has degree $4$ and vanishes at $\rho$.
Otherwise the functional equation of $\zeta$ excludes zeros in $0<\sigma<\frac12$ as well, so the Riemann
hypothesis holds for $\zeta$, and Theorem~\ref{thm:main} applies.
\end{proof}

This case division is Henriksson's (in the Hexagon version of \cite{He}). The first case gives an automorphic example. The
function of Theorem~\ref{thm:main} is not automorphic, as the next theorem shows.

\begin{theorem}\label{thm:aut}
The function $F$ of Theorem~\ref{thm:main} cannot agree outside finitely many Euler factors with the
standard $L$-function of an isobaric sum of unitary cuspidal automorphic representations over $\mathbb Q$.
\end{theorem}

\paragraph{Higher degrees.}
The examples give members with zeros off the critical line in every
integer degree $d\ge4$. Let $\chi_{-4}$ be the nonprincipal character
modulo $4$. The axioms (S1)--(S5) are preserved under products, and degrees
add, so $F(s)L(s,\chi_{-4})^{d-4}$ belongs to $\Sc$ and has degree $d$. It is
entire, has real coefficients, and vanishes at every zero of $F$. Its prime
coefficients are $c_p+(d-4)\chi_{-4}(p)$. By \eqref{eq:cnorm} and
\eqref{eq:block}, $\sum_p|c_p|/p<\infty$, so the mixed term contributes $O(1)$,
and the square of the character contributes $\log\log x+O(1)$ by Mertens'
theorem. Thus for $d>4$ the product satisfies the diagonal law with
$n=(d-4)^2$, and (iv) is lost. In the same way $\zeta(s)^d$ may
replace $\zeta(s)^4$ in the proof of Corollary~\ref{cor:uncond}. Thus, for every
integer $d\ge4$, some member of $\Sc$ of degree $d$ has a zero in
$\frac12<\sigma<1$, unconditionally. The construction can also be carried out
directly in degree $d$, with the sphere in $\R^d$ in place of $\R^4$ and the same
quartic local polynomials; Section~\ref{sec:why4} checks the two inequalities on
which the Fourier correction depends. For $d=5$ they hold even without the
Riemann hypothesis for $\zeta$. For each fixed $d\ge6$ they hold with the same
parameters, since matching mass and first moment still saves $(h/x)^2$. We do
not write out the remaining steps in these degrees. Products give
only integer degrees; Gu and Iskander announce examples in every real degree
$d>3$ \cite[Theorem~15.4]{GI}.

\paragraph{Formal verification.}
The existence statement of Theorem~\ref{thm:main} has been formalized in
Lean~4 \cite{Lean}. It asserts the existence of a function $F$, constructed at
one large $Y$, that is entire, lies in $\Sc$, has real coefficients and Euler
factors $P_{c_p}(p^{-s})^{-1}$ with $|c_p|\le\frac14$; satisfies a functional
equation with gamma data of degree $4$; has a real zero in
$\frac{21}{40}<\sigma<\frac{23}{40}$; and satisfies (iv). The estimates
\eqref{eq:selberg}, \eqref{eq:BT} and \eqref{eq:shiu} of Section~\ref{sec:inputs}
enter as hypotheses, each in a form implied by the published results, and the
Riemann hypothesis for $\zeta$ is taken from an existing Lean proof. The proof
uses the completion (ii) for one sufficiently large natural $Y$; its final
statement retains only the degree of the gamma data. It does not assert the
family for every sufficiently large real $Y$, the shrinking bounds of (iii),
simplicity or the nonreal zeros. Corollary~\ref{cor:uncond} and
Theorem~\ref{thm:aut} are outside the formalization. The page \cite{Lean}
gives the hypotheses verbatim and reports the independent checks of the
proof, all of which passed.

\subsection{Outline of the construction}\label{sec:outline}

There are two choices to make. We choose the coefficients at primes
$p\le Y$ to put the zeros where we want them. We use the primes
$p>Y$ to obtain the functional equation. The difficulty is that a
change at one prime changes the coefficients at all its multiples.
We describe how to make the two choices consistent.

\paragraph{How a short sum prescribes the zeros.}
Begin with $c_p=0$ at every prime. Since $P_0(X)=1-X^4$, the
Euler product is then $\zeta(4s)$. Only the fourth powers contribute.
To introduce a second term, take the primes in a short interval $\Pb$
just above $P=Y^{4/5}$ and give them equal negative coefficients
of total sum $-P^\beta$. Leave $c_p=0$ at the other primes up to $Y$.

Which coefficients below $Y$ can now be nonzero?
Since $P^2>Y$, an integer below $Y$ can contain at most one of the
chosen primes, and only to the first power. Thus the only terms are
\begin{equation}\label{eq:twotypes}
 \begin{array}{c|cc}
 n & k^4 & qk^4\quad(q\in\Pb)\\ \hline
 a(n) & 1 & c_q .
 \end{array}
\end{equation}
Near $\sigma=\beta$ and at bounded height, extending the two sums
over $k$ to infinity and replacing $q^{-s}$ by $P^{-s}$ suggests
\begin{equation}\label{eq:heur}
 \sum_{n<Y}\frac{a(n)}{n^s}
 \ \simeq\ \zeta(4s)\left(1+\sum_{q\in\Pb}c_q q^{-s}\right)
 \ \simeq\ \zeta(4s)(1-P^{\beta-s}).
\end{equation}
The zeros of the last factor are the points $s_j$ of Theorem~\ref{thm:main}.
Why should this short sum approximate the continued function
$F(s)$ at points where we have no bound for the tail of its
Dirichlet series?

\paragraph{Why spheres in four dimensions occur.}
Recall how Riemann obtains the functional equation of $\zeta$.
Poisson summation transforms a Gaussian into another Gaussian,
and Mellin integration gives the gamma factor. Here we want
$\Gamma(2s)n^{-s}$. Since integrating $e^{-\pi tr^2}$ against
$t^{2s}\dd t/t$ gives $\pi^{-2s}\Gamma(2s)r^{-4s}$, the radius
to associate with $n$ is $(n/B)^{1/4}$. The Gaussian in four
dimensions acquires the factor $t^{-2}$ under Fourier transformation.
We therefore seek the relation
\begin{equation}\label{eq:thetaheur}
 \Theta(t)=\sum_{n\ge1}a(n)e^{-\pi t\sqrt{n/B}}
           =t^{-2}\Theta(1/t)\qquad(t>0).
\end{equation}
Here $a(n)$ is the total mass distributed uniformly over the
sphere of radius $(n/B)^{1/4}$. To see the relevance of the
exponent $2$, change $t$ to $1/t$ in the Mellin integral. The
power $t^{2s}$ then becomes $t^{2-2s}$, giving $s\mapsto1-s$.

\paragraph{How to obtain the theta relation.}
Suppose for the moment that all the coefficients except $a(p)$
for $p>Y$ have been given. Call the resulting sequence $z$, with zeros
in those unfilled places. We wish to add masses only at the missing
primes. We first solve this linear problem, postponing the Euler product.

For a single sphere, adding its Fourier transform gives a sum
satisfying the required symmetry upon integration against a Gaussian.
But the transform is spread continuously over the radii. How can we
end with masses only at integers?

For each $x\ge Y$ replace unit mass at $x$ by a signed distribution
$D_x$ on nearby primes greater than $x$. Give the replacement total
mass one and mean $x$. The difference between the original and its
replacement then gives zero against every function $a+bu$ of the
label $u$. It follows from Taylor's theorem that the Fourier transform
of this difference is small in a suitable weighted integral.
For $x<Y$ use no replacement. The choice $B=Y^2$ makes the
transforms of these small spheres inexpensive in the same integral.

Write $Dz$ for the sum of the replacements and $Kz$ for the Fourier
transform of $z-Dz$. Thus the first symmetric sum is $z-Dz+Kz$.
Its unwanted continuous part is $Kz$. Subtract the same construction
applied to $Kz$. Two steps give
\begin{equation}\label{eq:twosteps}
 (z-Dz+Kz)-(Kz-D(Kz)+K^2z)
       = z-Dz+D(Kz)-K^2z .
\end{equation}
The only continuous term left is now $-K^2z$. Sections~\ref{sec:fourier}
and~\ref{sec:linear} prove convergence when we repeat this procedure,
and justify the transformations by integration against Gaussians.
In the limit the masses added to $z$ are
\begin{equation}\label{eq:overviewT}
 Tz=-Dz+D(Kz)-D(K^2z)+\cdots .
\end{equation}
All of them are at primes above $Y$.

\paragraph{How the Euler product is recovered.}
Start with trial values $c=(c_p)_{p>Y}$, and expand the Euler product.
Erase its coefficients at primes above $Y$, retaining all composite
coefficients. This gives the sequence $z(c)$ to which we apply the
linear construction. We need
\begin{equation}\label{eq:overviewfixed}
                 (Tz(c))_p=c_p\qquad(p>Y).
\end{equation}
For example, $c_2=0$ forces $a(16)=1$, so the entry at $16p$ retained
in $z(c)$ is $c_p$. If the new value at $p$ differs from $c_p$,
the entries at $16,p,16p$ no longer satisfy multiplicativity.

We start with zero trial values and use the returned values for the
next trial. The main question is how much changing the trials can
change the answer at a single prime $p$. In \eqref{eq:overviewT} the
terms containing $K$ are small. In the term $-Dz$, only integers in
short intervals just below $p$ can contribute. Among them the terms
$k^4q$ with $q>Y$ prime and $k\ge2$ are decisive. For $k$ made up of primes $p\le Y$ outside $\Pb$, where $c_p=0$, a change at $q$
is passed on to $k^4q$ without any decrease in size. But as $k$
increases, the interval in which $q$ must lie shortens by the factor
$k^4$. This accounts for the small constant
\begin{equation}\label{eq:smallconstant}
                    \sum_{k\ge2}k^{-4}=\zeta(4)-1=0.08232\ldots .
\end{equation}
The term $k=1$ is absent precisely because we erased the prime
coefficients. Even after the losses in counting primes, the resulting
factor is less than $0.88$. Sections~\ref{sec:euler} and~\ref{sec:oneprime}
bound the other contributions and give a contraction with factor $0.9$.

\paragraph{Why the zeros persist.}
We cannot simply discard the terms with $n\ge Y$ near $\sigma=\beta$.
Instead, we keep a mass together with its replacement when taking
the Mellin integral. The two moment conditions now cancel the constant
and linear terms of $u^{-s}$, just as they did for the Fourier transform.
Section~\ref{sec:zeros} uses this cancellation to pass from
\eqref{eq:heur} to an approximation for $F$ itself. Rouch\'e's
theorem then locates the zeros.

\paragraph{Sources and comparison.}
Gu \cite{Gu} introduced the radial Fourier construction in connection
with Selberg's orthogonality conjectures. Henriksson \cite{He} used a
block of primes to obtain zeros off the critical line in degree $25$,
unconditionally: in his Zenodo version through the Guth--Maynard
theorem on primes in short intervals, and in his Hexagon version
through the case division of Corollary~\ref{cor:uncond}.
Gu and Iskander \cite[Theorem~15.4]{GI} report a much stronger result
for every real $d>3$, on the Riemann hypothesis for $\zeta$. Henriksson's
case division makes the corollary unconditional.

In their construction the coefficients are completely multiplicative.
The local factors are $(1-a(p)p^{-s})^{-1}$ with $|a(p)|$ tending to
zero. Their completed function has no zeros in a central strip, and
almost all its zeros at large heights lie close to the two lines
$\sigma=1/d$ and $\sigma=1-1/d$. Here the local denominators have
four roots of modulus one. We locate a specified finite set of zeros
and make no assertion about the others.

Both arguments interpolate at primes. Gu and Iskander reproduce
polynomials of degree less than $k$ in $n^{1/d}$, for $k$ sufficiently large (in particular $k>(d-1)/2$),
by least squares on a recursively subdivided family of intervals
\cite[\S16]{GI}. They use a compactness argument to adjust the prime
coefficients and a main term simultaneously. For $d=4$ we can take
just two intervals at each starting point, reproduce linear functions
of $n$ itself and determine the coefficients by successive approximation.
Section~\ref{sec:why4} explains the restriction on the degree.

The two intervals, the local sieve estimate and the unconditional
degree-five construction are due to Codex (Astra 6.3). Gemini (Neon)
introduced the use of Selberg's mean square and the reduction to
degree four, originally with a separate count of square divisors.
Codex then observed that $a(q^2)=c_q^2$ makes square factors small, which reduces that count to one for cubes.

\section{Classical inputs}\label{sec:inputs}
There are two questions about primes. To distribute mass we need
\emph{lower} bounds for the number of available primes. To control
how much mass reaches any one prime we need \emph{upper} bounds,
both for primes and for sums of multiplicative functions.

\subsection{Primes}
The Riemann hypothesis for $\zeta$ enters the construction only
through the next two estimates. First, the explicit formula gives
$\psi(x)=x+O(\sqrt x\log^2 x)$ on this hypothesis \cite[Chs.~17--18]{Da}.
Subtracting the contributions of higher powers costs
$O(\sqrt x\log x)$. The remainder is $o(H)$ whenever
$\tfrac12 u^{0.51}\le H\le u$, so partial summation gives, uniformly
in this range,
\begin{equation}\label{eq:RHshort}
 \pi(u+H)-\pi(u)=\bigl(1+o(1)\bigr)\frac{H}{\log u}\qquad(u\to\infty).
\end{equation}
An interval of length $u^{0.32}$ is too short for that argument.
We use Selberg's mean-square estimate \cite{Se43}, with intervals of
length proportional to $u$, in the uniform form of Saffari and Vaughan
\cite[Lemma~5 and p.~22]{SV}. On the same hypothesis,
uniformly for $Z^{-1}\le\varpi\le1$,
\begin{equation}\label{eq:selberg}
 \int_Z^{2Z}\bigl|\psi(u+\varpi u)-\psi(u)-\varpi u\bigr|^2\dd u\ll \varpi Z^2\log^2Z .
\end{equation}
We also need two unconditional upper bounds. The constant
in the first one matters for the contraction.
We use the constant $2$ in the Brun--Titchmarsh inequality
of Montgomery and Vaughan \cite{MV},
\begin{equation}\label{eq:BT}
 \pi(u+y)-\pi(u)\le\frac{2y}{\log y}\qquad(u\ge1,\ y>1).
\end{equation}
For the remaining terms any absolute constant will do, provided
we retain the factor $1/\log X$. This is supplied by Shiu's theorem
\cite[Theorem~1]{Sh}. Suppose $g\ge0$ is multiplicative and
$g(n)\le 4^{\omega(n)}\tau_8(n)$, where $\omega$ counts distinct
prime divisors and $\tau_8$ counts ordered factorizations into eight
positive integers. For $2\le X^{1/4}\le H\le X$ we have
\begin{equation}\label{eq:shiu}
 \sum_{X-H<n\le X}g(n)\ll\frac{H}{\log X}\exp\Bigl(\sum_{q\le X}\frac{g(q)}{q}\Bigr),
\end{equation}
where $q$ runs over primes and the implied constant is absolute. (Shiu's hypotheses $g(q^j)\le A^j$ and $g(n)\ll_\epsilon n^\epsilon$ hold, with $A=32$.)

\subsection{The Fourier transform of a sphere in four dimensions}

Write $\hat f(\xi)=\int_{\R^4}f(x)e^{-2\pi ix\cdot\xi}\dd x$.
We need the transform of uniform probability measure $\sigma_r$ on
the sphere $|x|=r$, and the rate at which it changes when the radius
moves a little. The transform is a Bessel function, but the decay we
need can be read directly from its integral.

\begin{lemma}\label{lem:sphere}
$\hat\sigma_r(\xi)=J(2\pi r|\xi|)$, where
\begin{equation}\label{eq:J}
 J(v)=\frac2\pi\int_{-1}^1\sqrt{1-u^2}\,e^{ivu}\dd u=\frac{2J_1(v)}{v}=\sum_{j\ge0}\frac{(-1)^j(v/2)^{2j}}{j!\,(j+1)!}.
\end{equation}
Moreover $|J(v)|+|J'(v)|+|J''(v)|\le C(1+v)^{-3/2}$ for $v\ge0$.
\end{lemma}

\begin{proof}
By rotation invariance we may take $\xi=(|\xi|,0,0,0)$. Then $\hat\sigma_r(\xi)$ is the mean of $e^{-2\pi ir|\xi|u}$, where $u$ is the first coordinate of a
uniform point on the unit sphere $S^3$. The slice of $S^3$ at height $u$ is a $2$-sphere of radius $\sqrt{1-u^2}$, and
the arc-length factor is $(1-u^2)^{-1/2}$. So $u$ has density proportional to
\begin{equation}\label{eq:udens}
 (1-u^2)\cdot(1-u^2)^{-1/2}=\sqrt{1-u^2}\qquad(-1\le u\le1).
\end{equation}
This density is even, and
\begin{equation}\label{eq:semicircle}
 \int_{-1}^1\sqrt{1-u^2}\dd u=\frac\pi2,
\end{equation}
which gives the integral in \eqref{eq:J} with $v=2\pi r|\xi|$.
For the series we expand $e^{ivu}$. The odd powers integrate to zero, and
\begin{equation}\label{eq:umoments}
 \int_{-1}^1u^{2j}\sqrt{1-u^2}\dd u=\frac{\pi\,(2j)!}{2^{2j+1}\,j!\,(j+1)!}.
\end{equation}
The series in \eqref{eq:J} follows, and identifies the usual
Bessel function $J_1$ of order one. The quotient at zero is taken
by continuity.

Here is a direct proof of the decay, including the derivatives.
Differentiating $j=0,1,2$ times puts the factor $(iu)^j$ in the
integral. For $v\ge2$ the pieces within $1/v$ of either endpoint
contribute $O(v^{-3/2})$, since the weight vanishes like a square root.
On the remaining interval integrate by parts twice. For
$W(u)=(iu)^j\sqrt{1-u^2}$ and $b=1-1/v$, the resulting bound is
\begin{equation}\label{eq:Jparts}
 \left|\int_{-b}^b W(u)e^{ivu}\dd u\right|
 \ll \frac{v^{-1/2}}v+\frac{v^{1/2}}{v^2}
       +\frac1{v^2}\int_0^b(1-u)^{-3/2}\dd u
 \ll v^{-3/2}.
\end{equation}
The first two terms come from $W$ and $W'$ at the endpoints,
and the last from $W''$. For bounded $v$ the integral itself suffices.
\end{proof}

The Fourier transform of $e^{-\pi t|x|^2}$ on $\R^4$ is $t^{-2}e^{-\pi|\xi|^2/t}$. Averaging over $|\xi|=r$ and using polar
coordinates, with $|S^3|=2\pi^2$, gives for $t,r>0$
\begin{equation}\label{eq:gauss}
 2\pi^2\int_0^\infty e^{-\pi t\rho^2}\rho^3J(2\pi r\rho)\dd\rho=t^{-2}e^{-\pi r^2/t}.
\end{equation}
For a direct verification, use \eqref{eq:J} and integrate each term by the gamma integral. This gives
\begin{equation}\label{eq:gausscheck}
 2\pi^2\sum_{j\ge0}\frac{(-1)^j(\pi r)^{2j}}{j!\,(j+1)!}\cdot\frac{(j+1)!}{2(\pi t)^{j+2}}
 =t^{-2}\sum_{j\ge0}\frac{(-1)^j}{j!}\Bigl(\frac{\pi r^2}t\Bigr)^j,
\end{equation}
and the same computation with absolute values justifies the termwise integration.

\section{The parameters}\label{sec:params}

Three inequalities explain the choices below. The primes in the
block should be large enough that no pair has product below $Y$.
The block should be long enough to share out a total coefficient
$-P^\beta$ in amounts tending to zero. Finally, the short intervals
used at most starting points must be short enough for the Fourier
estimate and long enough for the exceptional set to be small.
In degree four these last two requirements suggest
$1/4<\theta_1<1/3$ (Section~\ref{sec:why4}).

We take
\begin{equation}\label{eq:params}
 \kappa=\frac{499}{500},\qquad \theta_1=\frac8{25},\qquad\theta_2=\frac{51}{100},\qquad \beta=\frac{11}{20},
\end{equation}
and a small constant $\delta>0$, chosen in Section~\ref{sec:oneprime}. Then $Y$ is taken sufficiently large in terms of $\delta$, and
\begin{equation}\label{eq:BP}
 B=Y^2,\qquad P=Y^{4/5},\qquad \Pb=\{p\text{ prime}:P<p\le P+P^{3/5}\}.
\end{equation}
Thus $P^2>Y$ and $\beta<3/5$. Taking $B$ larger than $Y$ makes
all the spheres with label below $Y$ small. The particular choice
$B=Y^2$ also makes the reflected term in the formula for the zeros
small.

We use the weight $n^{-\kappa}$ to sum absolute values of coefficients.
The closer $\kappa$ is to $1$, the easier it is to bound the contribution
of the large integers. We must keep $\kappa<1$ because we integrate
the same weight down to zero in the Fourier variable. We take
$\theta_2$ just above $1/2$ so that \eqref{eq:RHshort} is available
at every starting point.

Unless indicated otherwise, $C$ is independent of $Y$ and $\delta$
and can change from one occurrence to the next. The notation $o(1)$
refers to $Y\to\infty$ with $\delta$ fixed, uniformly in the allowed
coefficients and in primes $p>Y$.

\section{Replacing a mass by masses at primes}\label{sec:moving}

Think first of a unit mass at $x$. We want its replacement to lie
entirely to the right of $x$, so that every prime used is above $Y$
and the weight $u^{-\kappa}$ can only decrease. A positive average
over such primes would have mean greater than $x$. We shall bring
the mean back to $x$ by subtracting a small multiple of a second
average taken farther to the right.

\subsection{Ordinary and exceptional starting points}\label{sec:ordinary}

Let $x\ge Y$ and try $h=x^{\theta_1}$ first. Call $x$ \emph{ordinary} if each of the two windows
\begin{equation}\label{eq:windows}
 (x,\,x+h],\qquad (x+100h,\,x+101h]
\end{equation}
contains at least $0.99\,h/\log x$ primes. Otherwise call $x$
\emph{exceptional}, write $x\in E$, and use $h=x^{\theta_2}$ in both
intervals instead. For the latter choice, both left endpoints
$u$ satisfy $u\sim x$, so $h\ge\tfrac12 u^{0.51}$.
Thus \eqref{eq:RHshort} guarantees the required count in each
interval for large $Y$.

Write $\theta(x)$ for the exponent finally used, so that
$h=x^{\theta(x)}$. We shall sum over exceptional integers and integrate over exceptional
real numbers. The following lemma supplies both bounds.

\begin{lemma}\label{lem:E}
Assume the Riemann hypothesis for $\zeta$. For $X\ge Y$, the set $E\cap[X,2X]$ has measure $O(X^{0.682})$ and contains $O(X^{0.682})$ integers.
\end{lemma}

\begin{proof}
Selberg's estimate uses intervals of length proportional to $u$.
We therefore cover $[X,2X]$ by a bounded number of intervals
$[Z,1.0005Z]$ and use the common proportion $\varpi=0.999Z^{\theta_1-1}$
on each. There the original short length $h_1=x^{\theta_1}$ lies
between $Z^{\theta_1}$ and $1.0002Z^{\theta_1}$.

If $x$ is exceptional, take $u=x$ or $u=x+100h_1$ according to
which interval fails. Let $u'\in[u,u+1]$. Then
$u'\le1.0005Z+100h_1+1\le1.0006Z$, so $u'\in[Z,2Z]$ and
\begin{equation}\label{eq:lengths}
 0.9987\,h_1\le\varpi u'<h_1 .
\end{equation}
So the interval $(u',u'+\varpi u']$ lies in $(u,u+h_1+1]$ and can gain
at most one prime at the right. It therefore contains at most
$0.99h_1/\log x+1\le0.9913\,\varpi u'/\log x+1$ primes. Their
individual weights are at most $(1+o(1))\log x$. The higher powers
contribute $O(\log^2 Z)$, since for each exponent $j\ge2$ consecutive
$j$th powers at height $Z$ are separated by more than $h_1$.
We have found a whole unit interval on which
\begin{equation}\label{eq:deviation}
 \bigl|\psi(u'+\varpi u')-\psi(u')-\varpi u'\bigr|>0.008\,\varpi Z\qquad(u\le u'\le u+1).
\end{equation}
Denote the set of $u'\in[Z,2Z]$ with this deviation by $\mathcal E_Z$.
Each such point costs at least $(0.008\varpi Z)^2$ in the integrand of
\eqref{eq:selberg}. Hence
\begin{equation}
 |\mathcal E_Z|\ll \frac{\varpi Z^2\log^2 Z}{\varpi^2Z^2}=\frac{\log^2Z}{\varpi}\ll Z^{17/25}\log^2 Z .
\end{equation}
Both maps $x\mapsto u$ have derivative at least one. Thus the
exceptional $x$ occupy length at most $2|\mathcal E_Z|$.
For either map, distinct integers $x$ give unit intervals with
disjoint interiors. Their number is bounded by the same quantity.
Summing over the covering intervals and absorbing the logarithm
gives the assertion.
\end{proof}

\subsection{The replacement measure}\label{sec:replacement}

For $x\ge Y$ let $U_1,U_2$ be the uniform probability measures on the primes in the two windows \eqref{eq:windows}, with
means $b_1\in(x,x+h]$ and $b_2\in(x+100h,x+101h]$. Since $b_2-b_1\ge99h$ and $b_1-x\le h$, we may put
\begin{equation}\label{eq:D}
 D_x=(1+\lambda)U_1-\lambda U_2,\qquad \lambda=\frac{b_1-x}{b_2-b_1}\in\bigl[0,\tfrac1{99}\bigr].
\end{equation}
For $0<x<Y$ put $D_x=0$. For $x\ge Y$, the choice of $\lambda$ gives
\begin{equation}\label{eq:moments}
 \int\dd D_x=1,\qquad \int u\dd D_x(u)=x,\qquad
 |D_x|(\R)=1+2\lambda\le\tfrac{101}{99}.
\end{equation}
Here $|D_x|$ denotes total variation, so the negative weights count
positively in the last expression. The separation of the two
intervals by $99h$ keeps this cost close to one.
The lower bounds for the prime counts give
\begin{equation}\label{eq:individualweight}
 |D_x(\{p\})|\le\frac{\log x}{0.99h}
 \begin{cases}
   100/99 & \text{in the first interval},\\
   1/99 & \text{in the second interval},\\
   0 & \text{otherwise}.
 \end{cases}
\end{equation}

Write $D_x\phi=\int\phi(u)\dd D_x(u)$ for the weighted sum of the
values of a function $\phi$. We record the cancellation that will
be used twice, for the Fourier transform and for the Mellin integral.
Subtract $\phi(x)+(u-x)\phi'(x)$ from $\phi(u)$. The first two
identities in \eqref{eq:moments} remove this linear polynomial
from the difference. Taylor's theorem gives, for $x\ge Y$,
\begin{equation}\label{eq:taylorG}
 |\phi(x)-D_x\phi|
 \le \tfrac12(101h)^2\,\tfrac{101}{99}
    \sup_{x\le u\le x+101h}|\phi''(u)|.
\end{equation}

For a locally finite signed measure $\mu$ with $\int_Y^\infty x^{-\kappa}\dd|\mu|(x)<\infty$
we add the replacements one prime at a time, writing
$D\mu(\{p\})=\int D_x(\{p\})\dd\mu(x)$, or briefly $D\mu=\int D_x\dd\mu(x)$.
Only $Y\le x<p$ contributes at $p$. This is meaningful because each mass
$D_x(\{p\})$ is a Borel function of $x$. On a bounded range of $x$ the
sets of primes in the windows change at only finitely many points. On
each interval between them the threshold $0.99\,x^{\theta_1}/\log x$
increases strictly, so $\theta(x)$ also changes at only finitely many
points. Between all these points the prime sets and their means $b_1,b_2$
are constant, so $D_x(\{p\})$ depends continuously on $x$ through $\lambda$.
We shall need two estimates, one for
their total size and one for the contribution at a given prime.
Since each prime used exceeds $x$, we have
\begin{equation}\label{eq:normk}
 \nk\mu:=\int_0^\infty x^{-\kappa}\dd|\mu|(x),\qquad
 \nk{D\mu}\le\tfrac{101}{99}\int_Y^\infty x^{-\kappa}\dd|\mu|(x),
\end{equation}
including any mass at $Y$.

Now fix $p>Y$. Which $x$ can contribute to $p$?
For each $\theta=\theta_1,\theta_2$ and $j=0,100$ these $x$ lie in
\begin{equation}\label{eq:inverse}
 I_{\theta,j}(p)=\{x>0:x+jx^\theta<p\le x+(j+1)x^\theta\}.
\end{equation}
This is an interval of length less than $p^\theta$. Indeed,
on it $x+jx^\theta$ lies in $[p-x^\theta,p)$, where $x<p$, and its
derivative is at least one. In particular $x=p+O(p^\theta)$ throughout.
The distinction between these four possible intervals and the two
used for a given $x$ will matter in Section~\ref{sec:oneprime}.

\section{The Fourier correction}\label{sec:fourier}

The replacement at $x$ moves mass by at most $101h$. At low
frequencies the first two terms of Taylor's formula therefore
account for most of the transform, and both cancel. At high
frequencies we can use the decay of the transform itself. The
point at which these two bounds meet determines the saving.

Recall that $x$ labels the sphere of radius $(x/B)^{1/4}$.
In the Fourier variable write $|\xi|=(y/B)^{1/4}$. The ball of
this radius has volume $V_4y/B$, with $V_4=\pi^2/2$, so integration
of a radial function uses the constant density $(V_4/B)\dd y$.
By Lemma~\ref{lem:sphere} the transform of uniform mass one on
the first sphere has value
\begin{equation}\label{eq:Jy}
 J_y(x)=J(v),\qquad v=2\pi(xy/B^2)^{1/4}.
\end{equation}
The Fourier transform of the sphere at $x$ minus that of the replacement $D_x$ is therefore the density
\begin{equation}\label{eq:L}
 L_x(y)=\frac{V_4}B\bigl(J_y(x)-D_xJ_y\bigr),\qquad\text{and we put}\qquad K\mu(y)=\int L_x(y)\dd\mu(x).
\end{equation}
We shall use the Fourier transform only through its integral
against a Gaussian. Write $G_t(y)=\exp(-\pi t\sqrt{y/B})$.
Substitute $y=B\rho^4$ in \eqref{eq:gauss}. Since
$(V_4/B)\dd y=2\pi^2\rho^3\dd\rho$, we get
\begin{equation}\label{eq:Gpair}
 \begin{aligned}
 \frac{V_4}B\int_0^\infty G_t(y)J_y(u)\dd y&=t^{-2}G_{1/t}(u),\\
 \int_0^\infty G_t(y)L_x(y)\dd y
   &=t^{-2}\bigl(G_{1/t}(x)-D_xG_{1/t}\bigr).
 \end{aligned}
\end{equation}
The second identity follows by subtraction.

When we apply $K$ again we must control the weighted integral of
the resulting density. We shall also need a bound at individual
points, since this density could otherwise be concentrated on the
exceptional set. We keep both bounds in the norm
\begin{equation}\label{eq:norms}
 \ns f=\int_0^\infty y^{-\kappa}|f(y)|\dd y+\operatorname*{ess\,sup}_{y>0}\,y^{1-\kappa}|f(y)| .
\end{equation}
In particular $|f(y)|\le\ns f\,y^{\kappa-1}$ for almost all $y$. We identify $f$ with the measure $f(y)\dd y$ when applying $D$ or $K$.

\begin{lemma}\label{lem:kernel}
Put $\eta(x)=h/x$ for $x\ge Y$ and $\eta(x)=1$ for $x<Y$, and $m=\frac32-4(1-\kappa)=1.492$. Then
\begin{equation}\label{eq:kernel}
 \ns{L_x}\le C\,x^{-\kappa}\Bigl(\frac xB\Bigr)^{2\kappa-1}\eta(x)^{m}.
\end{equation}
\end{lemma}

\begin{proof}
For $x<Y$, Lemma~\ref{lem:sphere} gives $B|L_x(y)|\le C(1+v)^{-3/2}$. Let $x\ge Y$. Then $101h\le101x^{0.51}\le x$ for large $Y$, so $u\asymp x$ and $v(u)\asymp v(x)$ for
$x\le u\le x+101h$. With $\partial_uv=v/(4u)$,
\begin{equation}\label{eq:J2}
 \partial_u^2J_y(u)=J''(v)\frac{v^2}{16u^2}-J'(v)\frac{3v}{16u^2},\qquad\text{so}\qquad |\partial_u^2J_y(u)|\le Cx^{-2}(1+v)^{1/2}.
\end{equation}
Thus \eqref{eq:taylorG} saves the factor $(h/x)^2$, but the resulting
bound grows with $v$. For large $v$ we instead bound the original
and replacement transforms separately by Lemma~\ref{lem:sphere}.
Taking the better bound gives, also for $x<Y$,
\begin{equation}\label{eq:Lbound}
 B|L_x(y)|\le C\min\bigl\{\eta^2(1+v)^{1/2},\,(1+v)^{-3/2}\bigr\}\qquad(\eta=\eta(x)).
\end{equation}
Both parts of the norm measure $y^{1-\kappa}|L_x(y)|$, one by its
integral against $\dd y/y$ and one by its supremum. Change variables
to $v$. With $\gamma=4(1-\kappa)=0.008$ we have
\begin{equation}\label{eq:vint}
 \frac{\dd y}y=4\frac{\dd v}v,\qquad
 \frac{y^{1-\kappa}}B=x^{-\kappa}(x/B)^{2\kappa-1}(v/2\pi)^\gamma .
\end{equation}
The factor involving $x$ is precisely the one in \eqref{eq:kernel}.
It remains to bound $v^\gamma$ times the minimum in \eqref{eq:Lbound}.

The two bounds are comparable at $v=1/\eta$. Below that point
use Taylor's estimate. Up to $v=1$ the integral costs $O(\eta^2)$
because $\gamma>0$. The two remaining ranges give
\begin{equation}\label{eq:splitintegral}
 \eta^2\int_1^{1/\eta}v^{\gamma+1/2}\frac{\dd v}v\ll\eta^{3/2-\gamma},
 \qquad
 \int_{1/\eta}^\infty v^{\gamma-3/2}\frac{\dd v}v\ll\eta^{3/2-\gamma}.
\end{equation}
The first power of $v$ increases and the second decreases, so their
values at the common endpoint also bound the supremum.
Since $3/2-\gamma=m$, this proves the lemma.
\end{proof}

We next add the bounds for individual spheres. Only at exceptional
starts will the weighted mass alone be insufficient. We therefore
allow a second bound on each coefficient, with the very small
power $n^{0.002}$ available from the divisor bound. Write $\delta_n$
for unit mass at $n$.

\begin{lemma}\label{lem:small}
Let $z=\sum_nz_n\delta_n$ be a real discrete measure on the positive integers, and put
\begin{equation}\label{eq:inorm}
 \nI z=\nk z+\sup_{n\ge1}|z_n|\,n^{-0.002}.
\end{equation}
Then, if $\nI z<\infty$,
\begin{equation}\label{eq:small}
 \ns{Kz}\le CY^{-0.996}\nI z,\qquad \ns{Kf}\le CY^{-0.996}\ns f
\end{equation}
for every density $f$ with $\ns f<\infty$.
\end{lemma}

\begin{proof}
By \eqref{eq:L}, $|K\mu(y)|\le\int|L_x(y)|\dd|\mu|(x)$. The function
$L_x(y)$ is continuous in $y$ and Borel in $x$, hence jointly measurable.
Integrating against $y^{-\kappa}\dd y$ by Tonelli's theorem, and bounding
the supremum of an integral by the integral of the suprema, we get
$\ns{K\mu}\le\int\ns{L_x}\dd|\mu|(x)$. We bound the factor multiplying $x^{-\kappa}$ in \eqref{eq:kernel}, noting $2\kappa-1=0.996$.
If $x<Y$ it is at most $(Y/B)^{0.996}=Y^{-0.996}$. If $x\ge Y$ it is $B^{-0.996}x^{0.996-m(1-\theta(x))}$, and
\begin{equation}\label{eq:exponents}
 0.996-m(1-\theta_1)=-0.01856,\qquad 0.996-m(1-\theta_2)=0.26492 .
\end{equation}
The negative exponent lets us sum over all ordinary starts using
the weighted mass alone. The positive exponent would prevent this
on the exceptional set. We use its sparseness instead, first for
atoms and then for densities. On $[X,2X]$ Lemma~\ref{lem:E}
bounds the contribution of exceptional atoms, apart from an
absolute factor, by
\begin{equation}\label{eq:Eatoms}
 \begin{aligned}
 B^{-0.996}\sum_{n\in E\cap[X,2X]}|z_n|n^{-\kappa+0.26492}&\le CB^{-0.996}\nI z\,X^{0.682+0.002-0.998+0.26492}\\
 &=CB^{-0.996}\nI z\,X^{-0.04908},
 \end{aligned}
\end{equation}
since $|z_n|\le\nI z\,n^{0.002}$, and a density contributes at most
\begin{equation}\label{eq:Edens}
 \begin{aligned}
 B^{-0.996}\ns f\int_{E\cap[X,2X]}x^{\kappa-1}x^{-\kappa+0.26492}\dd x
 &\le CB^{-0.996}\ns f\,X^{0.682-1+0.26492}\\
 &=CB^{-0.996}\ns f\,X^{-0.05308}.
 \end{aligned}
\end{equation}
Summing over $X=2^iY$ gives \eqref{eq:small}.
\end{proof}

\section{The linear problem and the theta relation}\label{sec:linear}

Let $z$ be any discrete measure as in Lemma~\ref{lem:small} with
$\nI z<\infty$. We call this an input. Our aim is to add masses
at primes above $Y$ to obtain \eqref{eq:thetaheur}. We first
explain the alternating signs in \eqref{eq:overviewT}.

For a measure $\mu$ for which the integrals converge absolutely,
the Gaussian identity \eqref{eq:Gpair} pairs
$\mu-D\mu$ with the density $K\mu$. We want their sum to have
discrete part $z-D\mu$ and no continuous part. If we subtract
a density $f$ from $z$ before forming this pair, the condition
for cancellation is simply
\begin{equation}
                     f=K(z-f).
\end{equation}
This is a linear equation for $f$. For large $Y$ the second
bound in \eqref{eq:small} makes the norm of $K$ on densities
less than $1/2$. Hence the geometric series
\begin{equation}\label{eq:fseries}
 f=Kz-K^2z+K^3z-\cdots
\end{equation}
converges in the norm $\ns\cdot$, with $\ns f\le CY^{-0.996}\nI z$,
and gives $f=K(z-f)$. The space of densities is complete,
since after multiplication by $y^{1-\kappa}$ it is the intersection
of $L^1$ and $L^\infty$ for $\dd y/y$, with the sum of their norms.
Put
\begin{equation}\label{eq:T}
 \mu=z-f,\qquad Tz=-D\mu=-Dz+Df .
\end{equation}
Thus $Tz$ is a measure on the primes greater than $Y$, and $z\mapsto Tz$ is linear, because each of $D$, $K$ and the series \eqref{eq:fseries} is.
We write $(Tz)_p$ for the mass of $Tz$ at $p$, and regard $Tz$ as the sequence $((Tz)_p)_{p>Y}$.

\begin{lemma}\label{lem:theta}
For every input $z$, $z+Tz=(\mu-D\mu)+K\mu$, and for every $t>0$
\begin{equation}\label{eq:thetasplit}
 \int G_t\dd(z+Tz)=H(t)+t^{-2}H(1/t),\qquad H(t)=\int\bigl(G_t(x)-D_xG_t\bigr)\dd\mu(x).
\end{equation}
Consequently $\Theta_z(t):=\int G_t\dd(z+Tz)$ satisfies $\Theta_z(t)=t^{-2}\,\Theta_z(1/t)$.
\end{lemma}

\begin{proof}
The densities cancel because $K\mu=f$, proving the first assertion.
For fixed $t>0$ the function $y^\kappa G_t(y)$ is bounded.
Thus the absolute integral needed for interchanging the order of
integration satisfies
\begin{equation}
 \int\!\!\int G_t(y)|L_x(y)|\dd y\dd|\mu|(x)
    \le C_t\int\ns{L_x}\dd|\mu|(x)<\infty ,
\end{equation}
by the proof of Lemma~\ref{lem:small}. Fubini's theorem and
\eqref{eq:Gpair} now show that the $K\mu$ term contributes
$t^{-2}H(1/t)$. The $\mu-D\mu$ term contributes $H(t)$. Indeed
$G_t$ decreases and every prime used by $D_x$ exceeds $x$, so
$|D_x|G_t\le\frac{101}{99}G_t(x)\le C_tx^{-\kappa}$. Since $\nk\mu<\infty$,
Fubini's theorem gives $\int G_t\dd(D\mu)=\int D_xG_t\dd\mu(x)$. This proves \eqref{eq:thetasplit}, whose right side
has the required symmetry.
\end{proof}

The linear problem is solved. The rest of the construction chooses
$z$ so that $z+Tz$ also has the required Euler product.

\section{How the coefficients depend on the primes}\label{sec:euler}

The choice of local polynomial serves three purposes. Its roots
give the Ramanujan bound. When $c=0$ it gives just fourth powers.
Finally, the missing quadratic term makes the coefficient at a
prime square small whenever the coefficient at the prime is small.

\begin{lemma}\label{lem:unit}
For $-1<c<1$ all four roots of $P_c$ have modulus one. In the
factorization $P_c(X)=\prod_{j=1}^4(1-\alpha_jX)$ the product
of the $\alpha_j$ is $-1$.
\end{lemma}
\begin{proof}
Factor the polynomial over the reals,
\begin{equation}\label{eq:factor}
 1-cX+cX^3-X^4=(1-X^2)(1-cX+X^2).
\end{equation}
The last two roots are conjugate and have product one. The first
two are $1$ and $-1$. The parameters $\alpha_j$ are the reciprocals
of the roots, so the assertion follows.
\end{proof}

Let $a(n)$ be the multiplicative coefficients obtained by expanding
the Euler product with $|c_p|<1$. At each prime the four geometric
series give
\begin{equation}\label{eq:apk}
 |a(p^j)|\le\#\{(i_1,\ldots,i_4)\in\Z_{\ge0}^4:\textstyle\sum i_l=j\}
     =\binom{j+3}3 .
\end{equation}
Consequently $|a(n)|\le\tau_4(n)$. We shall need more than this
bound at the first two powers. Multiplying the series by its
denominator and comparing coefficients gives
\begin{equation}\label{eq:squareidentity}
 a(p)=c_p,\qquad a(p^2)=c_p^2,\qquad a(p^3)=c_p^3-c_p .
\end{equation}
In particular there is a linear term again at $p^3$. This explains
why we shall count multiples of large cubes separately.

\subsection{The prescribed and the variable coefficients}
We prescribe
\begin{equation}\label{eq:block}
 c_p=-\frac{P^\beta}{\#\Pb}\quad(p\in\Pb),\qquad c_p=0\quad(p\le Y,\ p\notin\Pb).
\end{equation}
The interval defining $\Pb$ has length $P^{3/5}$, so
\eqref{eq:RHshort} gives $\#\Pb\sim P^{3/5}/\log P$.
The individual coefficients on the block and their total weighted
mass are both small,
\begin{equation}\label{eq:plantedsize}
 \max_{q\in\Pb}|c_q|\ll P^{-1/20}\log P,\qquad
 \sum_{q\in\Pb}|c_q|q^{-\kappa}\le P^{\beta-\kappa}.
\end{equation}
For the remaining coefficients $c=(c_p)_{p>Y}$ we must likewise
control each entry and the total weighted mass. Use the norm
\begin{equation}\label{eq:cnorm}
 \nc c=\max\left\{\sup_{p>Y}|c_p|,\ \sum_{p>Y}|c_p|p^{-\kappa}\right\},
 \qquad \Bx=\{c:\nc c\le\delta\},\qquad 0<\delta\le\tfrac14 .
\end{equation}
By \eqref{eq:plantedsize} the prescribed coefficients are also at
most $\delta$ in absolute value once $Y$ is large; from now on we
assume this. For a trial sequence $c\in\Bx$ form $a=a(c)$
as above. The input for the linear problem is
\begin{equation}\label{eq:input}
 z(c)=\sum_{n\ge1}a(n)\delta_n-\sum_{p>Y}c_p\delta_p .
\end{equation}
Thus $z(c)$ retains the composite coefficients, even when they depend
on $c$, but leaves the primes above $Y$ free for the correction $Tz(c)$.

Write $\Qb$ for the primes in $\Pb$ together with the primes above
$Y$. At every other prime the local series is $1/(1-X^4)$. Thus
a nonzero coefficient is possible only at an integer of the form
\begin{equation}\label{eq:kr}
 n=k^4r,\qquad q\mid k\ \Longrightarrow\ q\notin\Qb,\qquad
 q\mid r\ \Longrightarrow\ q\in\Qb
 \quad(q\text{ prime}).
\end{equation}
In this factorization $a(k^4)=1$ and $a(n)=a(r)$.

\begin{lemma}\label{lem:mass}
Uniformly on $\Bx$, $\sum_n|a(n)|n^{-\kappa}<2$ and
$\nI{z(c)}\ll1$.
\end{lemma}
\begin{proof}
The primes outside $\Qb$ contribute at most $\zeta(4\kappa)$ to
the product of the local absolute sums. At $q\in\Qb$ the first
term after $1$ contributes $|c_q|q^{-\kappa}$. By \eqref{eq:apk}
the rest costs $O(q^{-2\kappa})$. Since every such $q$ exceeds $P$,
\begin{equation}\label{eq:massprod}
 \sum_n|a(n)|n^{-\kappa}
 \le\zeta(4\kappa)\exp\left(\sum_{q\in\Qb}|c_q|q^{-\kappa}
                    +O\left(\sum_{q>P}q^{-2\kappa}\right)\right)
 \le\zeta(4\kappa)e^{\delta+o(1)}<2.
\end{equation}
Here $\zeta(4\kappa)<1.083$, for example by summing through $20$
and bounding the tail by the integral. The individual bound
$\tau_4(n)\ll n^{0.002}$ completes the proof.
\end{proof}

\subsection{The change caused by a new choice of coefficients}
Take $c,c'\in\Bx$ and put
\begin{equation}\label{eq:eps}
 \varepsilon=\nc{c-c'},\qquad w=z(c)-z(c').
\end{equation}
We may assume $\varepsilon>0$. For $n=k^4q$ with $q>Y$ prime and
$k\ge2$ as in \eqref{eq:kr}, the difference is exactly $c_q-c'_q$.
At $n=q$ itself it is zero. We want to prove that all other
terms together have a small effect compared with $\varepsilon$.

For use in both the Euler product and Shiu's theorem, we need one
nonnegative multiplicative function $g$ which bounds the normalized
changes. At a variable prime, let it dominate both trial values
in units of $\delta$, plus their difference in units of $\varepsilon$.
Set
\begin{equation}\label{eq:h}
 g(q)=\frac{\max\{|c_q|,|c'_q|\}}{\delta}+\frac{|c_q-c'_q|}{\varepsilon}\quad(q>Y),
 \qquad g(q)=1\quad(q\in\Pb).
\end{equation}
For $q\in\Qb$ put $g(q^j)=4\binom{j+7}7$ for $j\ge2$.
At the other primes use the actual coefficients, $g(q^j)=1$ if
$4\mid j$ and zero otherwise. The binomial coefficient will arise
from the difference of two local series.

Since $\max\{|c_q|,|c'_q|\}\le|c_q|+|c'_q|$, the sum of $g(q)q^{-\kappa}$
over $q>Y$ is at most $\nc c/\delta+\nc{c'}/\delta+\nc{c-c'}/\varepsilon\le3$.
The block contributes $O(P^{3/5-\kappa})$. Thus
\begin{equation}\label{eq:Hprops}
 0\le g(q)\le2,\qquad
 \sum_q g(q)q^{-\kappa}\le3+o(1),\qquad
 g(n)\le4^{\omega(n)}\tau_8(n).
\end{equation}
It follows by the same Euler product estimate as in \eqref{eq:massprod}
that $\sum_n g(n)n^{-\kappa}\ll1$. Also $\sum_q g(q)/q\le4$ for
large $Y$, which keeps the exponential in \eqref{eq:shiu} bounded.

\begin{lemma}\label{lem:diff}
The difference $w_n$ vanishes unless $n$ has the form \eqref{eq:kr}
with a prime divisor above $Y$. For all $n$,
\begin{equation}\label{eq:diffbound}
 |w_n|\le\varepsilon g(n).
\end{equation}
If $r$ is composite and cube-free, this improves to
$|w_n|\le 2\delta\varepsilon g(n)$. Consequently, for every $n\ge1$,
\begin{equation}\label{eq:three}
 |w_n|\le\sum_{\substack{k\ge2,\ \ell>Y\ \text{prime}\\ k^4\ell=n}}|c_\ell-c'_\ell|+2\delta\varepsilon g(n)
   +\varepsilon g(n)\,\mathbf 1_{q^3\mid n\ \text{for some prime}\ q>P}.
\end{equation}
The sum has at most one term, since $\ell$ is the only prime whose exponent in $n$ is $1$ modulo $4$.
\end{lemma}

\begin{proof}
The support assertion follows from \eqref{eq:input} and \eqref{eq:kr}.
For cube-free $r$, \eqref{eq:squareidentity} gives an especially
simple proof. List the primes of $r$ with multiplicity as
$q_1,\ldots,q_l$. Then $a(r)=\prod_{i=1}^l c_{q_i}$.
Change these $l$ factors one at a time. Each difference costs at most
$\varepsilon g(q_i)$, and each unchanged factor costs at most
$\delta g(q_i)$. Since $g(q)^2\le4\le g(q^2)$ for $q\in\Qb$, this gives
\begin{equation}\label{eq:cubefree}
 |w_n|\le l\delta^{l-1}\varepsilon g(n)\qquad(l\ge1).
\end{equation}
For $l\ge2$ the factor $l\delta^{l-1}$ is at most $2\delta$.

For arbitrary $r$ we change one prime power at a time. Write $A_j(t)$
for the coefficient of $X^j$ in $1/P_t(X)$. Since
$P_{t'}(X)-P_t(X)=(t-t')(X-X^3)$, for $|t|,|t'|\le\delta$ we have
\begin{equation}\label{eq:Delta}
 \frac1{P_t(X)}-\frac1{P_{t'}(X)}=\frac{(t-t')(X-X^3)}{P_t(X)P_{t'}(X)},\qquad
 |A_j(t)-A_j(t')|\le2\binom{j+7}7|t-t'| .
\end{equation}
Indeed $1/(P_tP_{t'})$ is a product of eight geometric series with
parameters of modulus one, so the absolute value of the coefficient of $X^i$ in it is at most
$\binom{i+7}7$. Multiplication by $X-X^3$ gives at most
$\binom{j+6}7+\binom{j+4}7\le2\binom{j+7}7$.

Let $q^j\Vert n$ with $j\ge1$, and let $u_q$ and $v_q$ be the local
coefficients $A_j$ at $q$ for $c$ and for $c'$. We claim that
\begin{equation}\label{eq:localmaj}
 \max\{|u_q|,|v_q|\}+|u_q-v_q|/\varepsilon\le g(q^j).
\end{equation}
For $q\in\Qb$ and $j\ge2$ this follows from \eqref{eq:apk} and
\eqref{eq:Delta}, since $\binom{j+3}3+2\binom{j+7}7\le4\binom{j+7}7$.
For $j=1$ and $q>Y$ it follows from \eqref{eq:h}, since $\delta\le1$.
For $j=1$ and $q\in\Pb$, and at the primes outside $\Qb$, the two values coincide,
and they are at most $\delta\le1$ and $g(q^j)$ respectively.
Now $a(n)$ is the product of its local coefficients. Induction on the
number of primes, using $uU-vV=(u-v)V+u(U-V)$, gives
\begin{equation}
 \Bigl|\prod_qu_q-\prod_qv_q\Bigr|\le\varepsilon\prod_q\bigl(\max\{|u_q|,|v_q|\}+|u_q-v_q|/\varepsilon\bigr)\le\varepsilon g(n).
\end{equation}

Finally, \eqref{eq:three} sorts the integers $n=k^4r$ into cases. If
$r=1$ then $w_n=0$. If $r=q$ is prime, then $w_n=0$ for $q\in\Pb$,
since $c_q=c'_q$ there, and for $k=1$; for $q>Y$ and $k\ge2$ we have
$w_n=c_q-c'_q$. If $r$ is composite and cube-free we use the
improved bound. Otherwise $q^3\mid r$ for some $q\in\Qb$, and every
such $q$ exceeds $P$.
\end{proof}

\subsection{The total change}
The preceding estimates give $\nI w\ll\varepsilon$. For the
contraction we need the weighted sum with a constant less than one.
We sum the three terms of \eqref{eq:three} with the weights $n^{-\kappa}$.
The third is negligible, since
\begin{equation}\label{eq:cubemass}
 \sum_{\substack{n:\ q^3\mid n\ \mathrm{for\ some\ prime}\ q>P}}
       g(n)n^{-\kappa}
 \le \left(\sum_m g(m)m^{-\kappa}\right)
      \sum_{q>P}\sum_{j\ge3}4\binom{j+7}7q^{-j\kappa}=o(1).
\end{equation}
Here we have separated the exact power of $q$ dividing $n$.
The second costs $O(\delta\varepsilon)$, since $\sum_ng(n)n^{-\kappa}\ll1$.
Summing the first over $k$ first, we obtain
\begin{equation}\label{eq:wsum}
 \begin{aligned}
 \nk w&\le\sum_{k\ge2}k^{-4\kappa}
             \sum_{q>Y}|c_q-c'_q|q^{-\kappa}
                 +(C\delta+o(1))\varepsilon\\
 &\le\bigl(\zeta(4\kappa)-1+C\delta+o(1)\bigr)\varepsilon .
 \end{aligned}
\end{equation}
The same three terms will be summed when we estimate the change at
one prime. There we must count the multiples of cubes in a short
interval rather than in a convergent series.

\section{The new coefficient at one prime}\label{sec:oneprime}
The weighted sum \eqref{eq:wsum} suffices for the total mass.
It says little about the integers close to a given prime $p$.
For example, used alone on an interval of length $p^\theta$ near
$p$, it gives a bound of order $\varepsilon p^\kappa$. After
multiplying by the weight of one prime this would cost
$\varepsilon p^{\kappa-\theta}\log p$. We must gain the whole
factor $p^{\kappa-\theta}\log p$, with a little to spare.

\subsection{Which coefficients contribute at a given prime?}
Fix $p>Y$ and write $H_\theta=p^\theta$. For each of the two lengths
there are two possible intervals of contributing integers, by
\eqref{eq:inverse}. On either interval $x\sim p$ and $x^\theta\sim
H_\theta$, uniformly as $Y$ increases. The two weights in
\eqref{eq:individualweight} have numerators $100/99$ and $1/99$.
For each length we replace both interval sums by their maximum and add
the two weights; then we sum over the two lengths. This gives
\begin{equation}\label{eq:Dp}
 |(Dz)(\{p\})|\le
 (1+o(1))\frac{101}{99\cdot0.99}
 \sum_{\theta=\theta_1,\theta_2}\frac{\log p}{H_\theta}
 \max_I\sum_{\substack{n\in I\\n\ge Y}}|z_n|.
\end{equation}
For each $\theta$ the maximum is over intervals $I=(X-H_\theta,X]$
in $[p/2,p]$. Each contributing interval has length less than
$H_\theta$, so it lies in one of these, with $X$ its right endpoint. Thus we need bounds on the scale $H_\theta/\log p$.

\subsection{Multiples of large cubes}
The following estimate is needed for $g$ and also for the initial
trial with all variable coefficients zero. The distinction between
squares and cubes is useful here. Writing $n=mk^3$, we can arrange
to count either $k$ or $m$ over a range of at most $p^{1/4}$.
The shorter of our two intervals already has length $p^{0.32}$.

\begin{lemma}\label{lem:repeated}
Let $I$ be as in \eqref{eq:Dp}, of length $H=H_\theta$.
Suppose $G\ge0$ is multiplicative, with $G(q^j)\le4\binom{j+7}7$
for every prime power, $G(q^j)\le1$ for $q\le P$, and
$\sum_{q\le p}G(q)/q\le4$. Uniformly in $G$,
\begin{equation}\label{eq:cubes}
 \sum_{\substack{n\in I:\ q^3\mid n\ \mathrm{for\ some\ prime}\ q>P}}
 G(n)=o(H/\log p).
\end{equation}
\end{lemma}
\begin{proof}
First take an exact power $q^j\Vert n$ with $q>P$, $j\ge3$ and
$q^j\le p^{0.05}$. After division by $q^j$ we still have an interval
of length at least $p^{0.27}$, long enough for Shiu's theorem.
Its right endpoint is at least $p^{0.95}/2$, so the logarithm in
\eqref{eq:shiu} is comparable to $\log p$; Shiu's theorem applies,
since $4\binom{j+7}7=4\tau_8(q^j)$ gives $G(n)\le4^{\omega(n)}\tau_8(n)$. Multiplicativity and
$G(q^j)\le4\binom{j+7}7$ give a total contribution at most
\begin{equation}\label{eq:smallcube}
 C\frac H{\log p}\sum_{q>P}\sum_{j\ge3}\binom{j+7}7q^{-j}
 \ll\frac{H}{P^2\log p}.
\end{equation}

If instead $q^j>p^{0.05}$, put $k=q^{\lfloor j/3\rfloor}$.
Then $k^3\mid n$ and $k>p^{0.01}$, since $\lfloor j/3\rfloor\ge j/5$
for $j\ge3$. We can now afford to count all multiples of such cubes
using $G(n)\le n^{0.002}\le p^{0.002}$. Indeed the local factors at
$q\le P$ are at most one, and for $q>P\ge2^{5000}$ we have
$4\binom{j+7}7\le2^{10j}\le q^{0.002j}$.

For $k\le p^{1/4}$ count multiples of $k^3$ directly. Their number
is at most
\begin{equation}
 \sum_{p^{0.01}<k\le p^{1/4}}(H/k^3+1)\ll Hp^{-0.02}+p^{1/4}.
\end{equation}
For larger $k$ fix $m=n/k^3<p^{1/4}$. The interval of possible
$k$ has length $O(Hp^{-2/3}m^{-1/3})$ by the mean value theorem
applied to $(u/m)^{1/3}$ for $p/2\le u\le p$. Thus the count is
\begin{equation}\label{eq:largek}
 \ll\sum_{m<p^{1/4}}\left(Hp^{-2/3}m^{-1/3}+1\right)
 \ll Hp^{-1/2}+p^{1/4}.
\end{equation}
Both estimates are $o(H/\log p)$ even after multiplication by
$p^{0.002}$.
\end{proof}

\subsection{The terms which determine the constant}
\begin{lemma}\label{lem:interval}
For the change $w$ of \eqref{eq:eps} and the initial sequence $z(0)$,
uniformly for the intervals in \eqref{eq:Dp},
\begin{equation}\label{eq:interval}
 \begin{aligned}
 \sum_{n\in I}|w_n|
 &\le \left(\frac{2(\zeta(4)-1)}{\theta-0.005}
                  +C\delta+o(1)\right)\frac{\varepsilon H_\theta}{\log p},\\
 \sum_{n\in I}|z(0)_n|&=o(H_\theta/\log p).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Write $H=H_\theta$. We sum the three terms of \eqref{eq:three} over $I$.
The function $g$ satisfies the hypotheses of Lemma~\ref{lem:repeated},
since every prime of $\Qb$ exceeds $P$, so the third term
contributes $o(\varepsilon H/\log p)$. By Shiu's theorem the second
contributes at most
\begin{equation}
 2\delta\varepsilon\sum_{n\in I}g(n)\ll
            \delta\varepsilon H/\log p .
\end{equation}
This is why no numerical constant from Shiu's theorem is needed.

The first term remains: $n=k^4q$ with $q>Y$ prime and $k\ge2$,
each costing at most $\varepsilon$. For fixed $k$, the possible
$q$ lie in an interval of length $H/k^4$. We want the logarithm
of this length to be nearly $\theta\log p$, so first take
$k^4\le p^{0.005}$. Brun--Titchmarsh then gives the bound
\begin{equation}\label{eq:BTk}
 \frac{2H/k^4}{\log(H/k^4)}
 \le\frac{2}{\theta-0.005}\frac{H}{k^4\log p}.
\end{equation}
Summing over $k\ge2$ produces $\zeta(4)-1$. For the larger $k$
even counting all integers in place of $q$ costs only
\begin{equation}
 \sum_{p^{1/800}<k\le p^{1/4}}(H/k^4+1)
          \ll Hp^{-3/800}+p^{1/4}=o(H/\log p).
\end{equation}
This proves the first assertion.

For the second assertion let $G_0$ be the multiplicative function
with $G_0(q)=1$ and $G_0(q^j)=4\binom{j+7}7$ $(j\ge2)$ for $q\in\Pb$,
and $G_0(q^j)=1$ if $4\mid j$ and $0$ otherwise for $q\notin\Pb$. Then
$|z(0)_n|\le G_0(n)$ by \eqref{eq:apk}, and $\sum_qG_0(q)/q=\sum_{q\in\Pb}1/q=o(1)$.
By Lemma~\ref{lem:repeated} with $G=G_0$ (every prime of $\Pb$ exceeds $P$) we may omit the terms for which
$r$ contains a cube. The fourth powers contribute at most one term,
of size one, since their spacing near $p$ is of order $p^{3/4}$; and
$1=o(H/\log p)$. For all remaining nonzero terms $r>1$ is a cube-free
product of block primes (for $q>Y$ we have $c_q=0$, so
$a(q)=a(q^2)=0$ by \eqref{eq:squareidentity}), and \eqref{eq:squareidentity} gives
\begin{equation}
 |z(0)_n|\le \left(\max_{q\in\Pb}|c_q|\right)G_0(n).
\end{equation}
The maximum tends to zero by \eqref{eq:plantedsize}, and Shiu's
theorem bounds the sum of $G_0$ over $I$ by $O(H/\log p)$.
\end{proof}

\subsection{Combining the two estimates}
\begin{proposition}\label{prop:selfmap}
Fix $\delta>0$ small enough, then $Y$ large enough. For all $c,c'\in\Bx$,
\begin{equation}\label{eq:contraction}
 \nc{Tz(c)-Tz(c')}\le\tfrac9{10}\,\nc{c-c'},\qquad \nc{Tz(0)}\le\tfrac1{10}\,\delta .
\end{equation}
In particular $Tz(c)\in\Bx$ for every $c\in\Bx$.
\end{proposition}

\begin{proof}
For distinct trials the notation is that of \eqref{eq:eps}.
By linearity the difference is $Tw=-Dw+Df_w$, where
$f_w=Kw-K^2w+\cdots$. First consider $Dw$. The factor
$\log p/H_\theta$ in \eqref{eq:Dp} cancels the $H_\theta/\log p$
in Lemma~\ref{lem:interval}. Hence the coefficient of
$\varepsilon$ in the pointwise bound, apart from $C\delta+o(1)$,
is at most
\begin{equation}\label{eq:pointwise}
 \frac{101}{99\cdot0.99}
 \left(\frac2{0.315}+\frac2{0.505}\right)
 \left(\frac{\pi^4}{90}-1\right)
 =0.87461\ldots<0.88 .
\end{equation}
For the total weighted mass, \eqref{eq:normk} and \eqref{eq:wsum}
give the smaller bound
\begin{equation}\label{eq:totalT}
 \nk{Dw}\le\tfrac{101}{99}\nk w
       \le(0.09+C\delta+o(1))\varepsilon,
\end{equation}
since $\zeta(4\kappa)-1<0.083$.

We now account for the density. For any $f$ of finite norm, the
intervals in \eqref{eq:inverse} have length at most $p^\theta$,
whereas each weight in \eqref{eq:individualweight} is
$O(p^{-\theta}\log p)$. On these intervals
$|f(x)|\ll\ns f p^{\kappa-1}$ almost everywhere. Thus
\begin{equation}\label{eq:Df}
 |(Df)(\{p\})|\ll\ns f\,p^{\kappa-1}\log p\ll\ns f,\qquad
 \nk{Df}\le\tfrac{101}{99}\ns f .
\end{equation}
Since $\nI w\ll\varepsilon$, the series in \eqref{eq:fseries}
gives $\ns{f_w}\ll Y^{-0.996}\varepsilon$. This proves
$\nc{Tw}\le(0.88+C\delta+o(1))\varepsilon$. Choose $\delta$ so that
$C\delta\le0.01$, then take $Y$ sufficiently large.

It remains to check the size of the first iterate. The density
costs $O(Y^{-0.996})$ by Lemma~\ref{lem:mass} and \eqref{eq:Df}.
For $Dz(0)$ the pointwise bound is $o(1)$ by \eqref{eq:Dp} and
Lemma~\ref{lem:interval}. For the weighted sum, separate the pure
fourth powers from the integers containing a block prime. The former
give a tail of a convergent series. For the latter, the product of
the absolute local sums on the block is $1+o(1)$ by
\eqref{eq:plantedsize} and the proof of Lemma~\ref{lem:mass}. Removing
the constant term leaves
\begin{equation}
 \nk{Dz(0)}\ll \sum_{k\ge Y^{1/4}}k^{-4\kappa}
                      +\zeta(4\kappa)o(1)=o(1).
\end{equation}
Thus $\nc{Tz(0)}\le\delta/10$ for sufficiently large $Y$, and
$\nc{Tz(c)}\le\delta/10+0.9\nc c\le\delta$ as required.
\end{proof}

\section{The fixed point and the Selberg axioms}\label{sec:fixed}

Successive approximation now gives prime coefficients above $Y$ that reproduce themselves under $T$. For these, the Euler product coefficients satisfy the theta relation, and Riemann's
Mellin integral turns that relation into the functional equation. The remaining axioms follow from the shape of the local factors.

\begin{proposition}\label{prop:fixed}
There is exactly one $c\in\Bx$ with $Tz(c)=c$. For it, $a=z+Tz$, and
\begin{equation}\label{eq:thetarel}
 \Theta(t):=\sum_{n\ge1}a(n)\exp\bigl(-\pi t\sqrt{n/B}\bigr)=t^{-2}\,\Theta(1/t)\qquad(t>0).
\end{equation}
\end{proposition}

\begin{proof}
Start with $c^{(0)}=0$ and put $c^{(k+1)}=Tz(c^{(k)})$.
Proposition~\ref{prop:selfmap} keeps every iterate in $\Bx$.
The first change is at most $\delta/10$ and each subsequent change
is at most $9/10$ of its predecessor. Summing the geometric series,
\begin{equation}\label{eq:iterate}
 \nc{c^{(l)}-c^{(k)}}\le
 \frac{\delta}{10}\sum_{j=k}^{l-1}(9/10)^j
 \le\delta(9/10)^k\qquad(l>k).
\end{equation}
In particular every coordinate has a limit $c_p$. Let $l\to\infty$
first on any finite set of primes, then increase the set. This gives
both bounds defining $\Bx$ and the remainder estimate
$\nc{c-c^{(k)}}\le\delta(9/10)^k$.
By continuity in \eqref{eq:contraction} we have $c=Tz(c)$.
The distance between two solutions would be at most nine tenths
of itself, proving uniqueness in $\Bx$.

We can now restore the erased coefficients in \eqref{eq:input}.
They are exactly the masses of $Tz$, so $a=z+Tz$ and
Lemma~\ref{lem:theta} gives \eqref{eq:thetarel}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(i), (ii) and (iv)]
Take $c$ from Proposition~\ref{prop:fixed} and let $F$ be \eqref{eq:F}. All $|c_p|<1$: for $p>Y$ by \eqref{eq:cnorm}, since $\delta\le\frac14$, and on the block by \eqref{eq:plantedsize}, for large $Y$.

\smallskip\noindent\emph{The Dirichlet series and Euler product.}
We have $a(1)=1$ and $|a(n)|\le\tau_4(n)\ll_\epsilon n^\epsilon$
by \eqref{eq:apk}. This gives (S1) and (S4). For $\sigma>1$,
expanding the logarithm of each geometric factor gives
\begin{equation}
 b(p^j)=\frac1j\sum_{l=1}^4\alpha_{p,l}^j,\qquad |b(p^j)|\le4/j ,
\end{equation}
where $\alpha_{p,1},\dots,\alpha_{p,4}$ are the inverse roots $\alpha_j$ of
Lemma~\ref{lem:unit} for $c=c_p$.
Thus (S5) holds with $\vartheta=0$.

\smallskip\noindent\emph{Continuation and symmetry.}
As $t\to\infty$ the first Gaussian already gives exponential decay.
Indeed, for $t\ge1$,
\begin{equation}
 |\Theta(t)|\le e^{-\pi(t-1)/\sqrt B}
       \sum_{n\ge1}\tau_4(n)e^{-\pi\sqrt{n/B}}\ll_Y e^{-\pi t/\sqrt B}.
\end{equation}
At zero we have the corresponding bound by \eqref{eq:thetarel}.
The Mellin integral therefore converges for all $s$. Splitting at
one and changing $t$ to $1/t$ on the lower half gives
\begin{equation}\label{eq:Lambda}
 \Lambda(s):=\int_0^\infty\Theta(t)\,t^{2s}\frac{\dd t}t=\int_1^\infty\Theta(t)\bigl(t^{2s}+t^{2-2s}\bigr)\frac{\dd t}t .
\end{equation}
The right side is entire and invariant under $s\mapsto1-s$.
On $|s|\le T$ it is $O_Y(\exp(C_Y(T+1)\log(T+2)))$ by comparison
with the gamma integral. For $\sigma>1$ absolute convergence
allows termwise integration on the left. Substituting
$u=\pi t\sqrt{n/B}$ gives the factor
$\Gamma(2s)(B/\pi^2)^s n^{-s}$, whence
\begin{equation}\label{eq:completion}
 \Lambda(s)=A(s)F(s),\qquad A(s)=(B/\pi^2)^s\,\Gamma(2s).
\end{equation}
Since $1/\Gamma$ is entire of order $1$, $F=\Lambda/A$ is entire of finite order. This is (S2) with $m=0$. The coefficients are real, so $\overline{\Lambda(1-\bar s)}=\Lambda(1-s)=\Lambda(s)$.
This is (S3) with $Q=B/\pi^2$, $k=1$, $\lambda_1=2$, $\mu_1=0$, $\varepsilon=1$, and $F$ has degree $4$ and conductor $256B^2$. Lemma~\ref{lem:unit} gives the rest of (i).

\smallskip\noindent\emph{(iv).} By \eqref{eq:cnorm}, $\sum_{p>Y}|c_p|^2/p\le\delta\sum_{p>Y}|c_p|p^{-\kappa}\le\delta^2$, and only finitely many $p\le Y$ have $c_p\ne0$.
So $\sum_{p\le x}|a(p)|^2/p$ is bounded, and Conjecture A would force $n_F=0$, although $F\ne1$.
\end{proof}

\section{Locating the zeros}\label{sec:zeros}

The remaining question is why the short sum in \eqref{eq:heur}
predicts zeros of the continued function. Lemma~\ref{lem:mass}
gives absolute convergence at $\kappa=0.998$. It gives no licence
to sum the Dirichlet series at $\beta=0.55$.

One could expand $\Theta(t)$ on the right of \eqref{eq:Lambda}.
This gives rapidly convergent series, but the Gaussian at $t=1$
is $\exp(-\pi\sqrt{n/B})$, so the natural length is $B=Y^2$.
The prescribed coefficients stop at $Y$. For the intervening
terms the absolute bound alone gives, for $\sigma\le\kappa$,
\begin{equation}\label{eq:trivialtail}
 \sum_{Y\le n\le Y^2}|a(n)|n^{-\sigma}\le Y^{2(\kappa-\sigma)}\sum_{n}|a(n)|n^{-\kappa}\le2\,Y^{2(\kappa-\sigma)},
\end{equation}
which grows like $Y^{0.896}$ at $\sigma=\beta$.

Instead of splitting at $t=1$, we use the decomposition
$\Theta(t)=H(t)+t^{-2}H(1/t)$ from \eqref{eq:thetasplit}.
In $H(t)$ each mass above $Y$ is still paired with its replacement.
Keeping the pair together will let us truncate at $Y$ in \emph{both}
halves of the Mellin integral.

\subsection{Integrating a pair}
For a function $\phi$ put $\Delta_x\phi=\phi(x)-D_x\phi$.
The two functions of interest are $u\mapsto u^{-s}$ and the
Gaussian $G_t$. The first gives the saving. An absolute bound for
the second justifies interchanging the integrals.

\begin{lemma}\label{lem:pair}
For $x\ge Y$ and $0<\sigma<1$ we have
\begin{align}
 |\Delta_x(u\mapsto u^{-s})|&\ll |s(s+1)|x^{-\sigma-0.98},
       \label{eq:pairpower}\\
 \int_0^\infty|\Delta_xG_t|\,t^{2\sigma}\,\frac{\dd t}t
       &\ll_\sigma B^\sigma x^{-\sigma-0.98}.
       \label{eq:pairG}
\end{align}
\end{lemma}

\begin{proof}
Since $h\le x^{0.51}$, the factor $h^2/x^2$ in a second derivative
estimate is at most $x^{-0.98}$. For $u^{-s}$ apply
\eqref{eq:taylorG} with second derivative $s(s+1)u^{-s-2}$.
For the Gaussian put $w=\pi t\sqrt{u/B}$. Direct differentiation gives
\begin{equation}\label{eq:G2u}
 \partial_u^2G_t(u)=u^{-2}\,\frac{w+w^2}4\,e^{-w}.
\end{equation}
For $x\le u\le x+101h\le2x$ we have $w_x\le w\le2w_x$, where $w_x=\pi t\sqrt{x/B}$, so $|\partial_u^2G_t(u)|\le Cx^{-2}(w_x+w_x^2)e^{-w_x}$. The substitution $t\mapsto w_x$ gives
\begin{equation}\label{eq:G2}
 \int_0^\infty x^{-2}(w_x+w_x^2)e^{-w_x}\,t^{2\sigma}\,\frac{\dd t}t=C_\sigma B^\sigma x^{-\sigma-2},
\end{equation}
and \eqref{eq:pairG} follows from \eqref{eq:taylorG}.
\end{proof}

\subsection{The exact formula}
For the fixed point let $\mu=z-f$ as in \eqref{eq:T}. The Mellin
transform of $G_t(x)$ introduces $x^{-s}$, so the quantity we
must estimate is
\begin{equation}\label{eq:M}
 M(s)=\int \Delta_x(u\mapsto u^{-s})\dd\mu(x).
\end{equation}
Below $Y$ the integrand is simply $x^{-s}$ because $D_x=0$.

\begin{proposition}\label{prop:approx}
For $0.02<\sigma<0.98$ the integral \eqref{eq:M} converges absolutely, and
\begin{equation}\label{eq:approx}
 F(s)=M(s)+\frac{A(1-s)}{A(s)}\,M(1-s).
\end{equation}
\end{proposition}

\begin{proof}
We check absolute convergence before separating the two Mellin
integrals. Above $Y$, \eqref{eq:pairpower} bounds the contribution to
$M(s)$ by
\begin{equation}\label{eq:Hlarge}
 C|s(s+1)|\int_{[Y,\infty)}x^{-\sigma-0.98}\dd|\mu|(x)
 \le C|s(s+1)|Y^{\kappa-\sigma-0.98}\nk\mu .
\end{equation}
Here $\sigma+0.98>\kappa$. Below $Y$ there are finitely many atoms
and the density $-f$. Since $\sigma<\kappa$, the absolute contribution
of the density is at most
\begin{equation}\label{eq:smallM}
 \int_0^Y x^{-\sigma}|f(x)|\dd x
 \le Y^{\kappa-\sigma}\nk f .
\end{equation}

For the double integral defining the Mellin transform of $H$,
use \eqref{eq:pairG} above $Y$. Below $Y$, integrating the Gaussian
against $t^{2\sigma}\dd t/t$ gives $A(\sigma)x^{-\sigma}$.
Thus the same two estimates justify Fubini's theorem, and
\begin{equation}\label{eq:HMellin}
 \int_0^\infty H(t)t^{2s}\frac{\dd t}t=A(s)M(s).
\end{equation}
The strip is invariant under $s\mapsto1-s$. Hence the transform
of $t^{-2}H(1/t)$ is $A(1-s)M(1-s)$ by substitution.
Adding the two transforms gives $\Lambda(s)$ by \eqref{eq:Lambda}.
Division by $A(s)$ proves \eqref{eq:approx}.
\end{proof}

\subsection{Reduction to the prescribed coefficients}
Use the rectangle $\mathcal R=\{0.44\le\sigma\le0.56,\ |\tau|\le8\}$,
which contains all our discs and their reflections for large $Y$.
We claim that uniformly there
\begin{equation}\label{eq:Mfinite}
 M(s)=\sum_{n<Y}\frac{a(n)}{n^s}+O\bigl(Y^{-0.42}\bigr).
\end{equation}
Indeed the atoms below $Y$ give precisely the displayed sum.
By Lemma~\ref{lem:mass} and \eqref{eq:fseries},
$\nk\mu\ll1$ and $\nk f\ll Y^{-0.996}$. Thus \eqref{eq:Hlarge}
and \eqref{eq:smallM} bound the two remainders by
\begin{equation}
 Y^{\kappa-\sigma-0.98}\le Y^{-0.422},
 \qquad Y^{\kappa-\sigma-0.996}\le Y^{-0.438},
\end{equation}
respectively, up to constant factors. This proves \eqref{eq:Mfinite}.

\subsection{The zeros of the short sum and of the continued function}
Fix $|j|\le\log P$ and write $\mathcal D_j$ for the disc of
radius $1/\log P$ about $s_j$. For large $Y$ it lies in $\mathcal R$,
and $P^{\beta-\sigma}\le e$ there. Recall the two types of terms
in \eqref{eq:twotypes}. Even a repeated prime in the block would
give $n>P^2>Y$. Hence
\begin{equation}\label{eq:finite}
 \sum_{n<Y}\frac{a(n)}{n^s}=\sum_{k<Y^{1/4}}k^{-4s}+
       \sum_{q\in\Pb}c_q q^{-s}\sum_{k<(Y/q)^{1/4}}k^{-4s}.
\end{equation}

We first complete both sums over $k$ to $\zeta(4s)$.
By comparison with an integral, the tail beyond $U^{1/4}$ costs
$O(U^{1/4-\sigma})$ uniformly here. In the second sum $U=Y/q$
can be as small as $Y/(2P)$, but the sum of the absolute weights
$|c_q|q^{-\sigma}$ is at most $P^{\beta-\sigma}\le e$.
Thus the total remainder is
\begin{equation}\label{eq:ktails}
 \ll Y^{1/4-\sigma}+(Y/(2P))^{1/4-\sigma}\ll Y^{-3/50}.
\end{equation}
The second tail determines the exponent. Indeed $Y/P=Y^{1/5}$
and $(1/4-\beta)/5=-3/50$, while shifting $\sigma$ by
$1/\log P$ changes the bound by only a constant factor.

Next replace each $q^{-s}$ by $P^{-s}$. The derivative of $u^{-s}$
is $O(P^{-\sigma-1})$ on the block, since the height remains
bounded. Its length is $P^{3/5}$ and $\sum_{q\in\Pb}|c_q|=P^\beta$,
so this replacement costs
\begin{equation}\label{eq:blockerr}
 \ll P^\beta P^{3/5}P^{-\sigma-1}\ll P^{-2/5}.
\end{equation}
Using $\sum_{q\in\Pb}c_q=-P^\beta$, we have proved on $\mathcal D_j$
\begin{equation}\label{eq:main}
 \sum_{n<Y}\frac{a(n)}{n^s}=\zeta(4s)\bigl(1-P^{\beta-s}\bigr)+O(Y^{-3/50}).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}(iii)]
We have estimated $M(s)$ on $\mathcal D_j$ by \eqref{eq:Mfinite}
and \eqref{eq:main}. It remains to check that the reflected term
is smaller than the remainder already allowed. Since $4(1-\sigma)\ge1.76$,
the sums over $k$ in \eqref{eq:finite} at $1-s$ are bounded absolutely.
The quotient $\Gamma(2-2s)/\Gamma(2s)$ is bounded on $\mathcal R$. Consequently
\begin{equation}\label{eq:reflect}
 \begin{aligned}
 |M(1-s)|&\ll1+P^{\beta-1+\sigma}\ll Y^{2/25},\\
 \left|\frac{A(1-s)}{A(s)}\right|&\ll B^{1-2\sigma}\ll Y^{-1/5}.
 \end{aligned}
\end{equation}
These powers are obtained by putting $\sigma=\beta$, since
$|\sigma-\beta|\le1/\log P$ changes each bound by at most a constant.
The product is $O(Y^{-3/25})$, and \eqref{eq:approx} gives
\begin{equation}\label{eq:Fmain}
 F(s)=\zeta(4s)\bigl(1-P^{\beta-s}\bigr)+O(Y^{-3/50})\qquad(s\in\mathcal D_j).
\end{equation}
To compare the functions on a fixed circle put
$u=(s-s_j)\log P$. Then $P^{\beta-s}=e^{-u}$. On $|u|=1$ the
continuous function $|1-e^{-u}|$ has a positive minimum. Moreover
$|1/\zeta(4s)|\le\zeta(4\sigma)\le\zeta(2)$ throughout the disc.
Thus for large $Y$ the remainder in \eqref{eq:Fmain} is smaller than
the main term on the boundary. The latter has just one zero inside,
a simple zero at $u=0$. By Rouch\'e's theorem the same count,
including multiplicity, holds for $F$.

For the distance to the centre, $(1-e^{-u})/u$ extends across zero
and has no zeros on $|u|\le1$. Evaluating \eqref{eq:Fmain} at
$\rho_j$ therefore gives
\begin{equation}
 |\rho_j-s_j|\log P=|u|\ll|1-e^{-u}|\ll Y^{-3/50}.
\end{equation}
The discs are disjoint. Only the central disc meets the real axis,
and its unique zero is real by conjugation. Since $\beta>1/2$,
all the discs lie to the right of the critical line for large $Y$.
\end{proof}

\section{Nonautomorphy}\label{sec:aut}

An obstruction is already visible in the coefficient of $X^4$
in the local denominator. We explain why a constant value of $-1$
at almost every prime is impossible for an automorphic determinant.

\begin{proof}[Proof of Theorem~\ref{thm:aut}]
At an unramified prime the reciprocal of a standard local factor
of rank $m$ is $\prod_{j=1}^m(1-\alpha_{p,j}X)$ with all parameters
nonzero. Their product is the value at $p$ of the central character,
the character by which scalar matrices act. For an isobaric sum the
central characters multiply. Since the summands are unitary, the
product is a unitary id\`ele class character of $\mathbb Q$.

Over $\mathbb Q$ such a character is a Dirichlet character times
an imaginary power of the norm \cite[\S\S7--8]{HeckeQ}. Thus for
some Dirichlet character $\chi$ modulo $f$ and some real $t$,
\begin{equation}\label{eq:detchar}
 \prod_{j=1}^m\alpha_{p,j}=\chi(p)p^{it}
             \qquad\text{at all but finitely many primes}.
\end{equation}
If the local factors agreed with ours, their degrees would give
$m=4$. Comparing the leading coefficients would then give
$\chi(p)p^{it}=-1$ for all sufficiently large primes.

Choose two distinct such primes $p,q\equiv1\bmod f$ by Dirichlet's
theorem \cite[Chs.~1, 4]{Da}. Both $t\log p$ and $t\log q$ would be odd multiples of
$\pi$, so $t\ne0$. Hence $\log p/\log q$ would be rational, contrary to unique
factorization.
\end{proof}

There is also a proof using Theorem~\ref{thm:main}(iv).
The incomplete Rankin--Selberg product with the contragredient
would have a pole at one \cite{JS,Shah}; the finitely many omitted local
factors are finite and nonzero at one \cite{JS}. In its logarithm the
prime terms give $\sum_p|a(p)|^2p^{-s}$ outside the omitted set.
The terms of exponent $j\ge2$ are bounded for real $s\ge1$ by
$16/(jp^j)$, since all four parameters have modulus one.
The logarithm would therefore remain bounded as $s$ decreases
to one, a contradiction.

\section{Why degree four}\label{sec:why4}

There are two competing requirements on the shorter length
$x^{\theta_1}$. Shortening the intervals improves the Fourier
estimate at ordinary points, but leaves more exceptional points.
We isolate the restriction this imposes on the argument.

In dimension $d$ the label $x$ stands for the sphere of radius
$(x/B)^{1/d}$, so that $v=2\pi(xy/B^2)^{1/d}$ and $\dd y/y=d\,\dd v/v$.
The spherical average and its first two derivatives
are $O((1+v)^{-(d-1)/2})$ by the usual Bessel estimate \cite{Wa}.
For $d=3,4,5$ and $\kappa<1$ sufficiently close to one, the split
at $v=x/h$ in Lemma~\ref{lem:kernel} gives the saving
$(h/x)^{m_d}$. The radial weight subtracts $d(1-\kappa)$ from
the decay exponent, giving
\begin{equation}\label{eq:md}
 m_d=\frac{d-1}2-d(1-\kappa).
\end{equation}
Thus for $h=x^\theta$ the factor multiplying $x^{-\kappa}$
in Lemma~\ref{lem:small} becomes
\begin{equation}\label{eq:smallfactor}
 B^{1-2\kappa}x^{2\kappa-1-m_d(1-\theta)} .
\end{equation}
At ordinary points we can sum against the weighted mass if the
exponent of $x$ is nonpositive. At exceptional points we sum
over $O(X^\nu)$ integers in $[X,2X]$, allowing $O(X^\epsilon)$
per coefficient for arbitrarily small fixed $\epsilon>0$.
For densities we have the stronger bound $O(X^{\kappa-1})$.
The two sufficient inequalities, with a strict margin, are therefore
\begin{align}
 2\kappa-1 &< m_d(1-\theta_1), \label{eq:ordinaryreq}\\
 \nu &< 1-\kappa+m_d(1-\theta_2). \label{eq:exceptionreq}
\end{align}

On the Riemann hypothesis we may take $\theta_2$ just above $1/2$
and $\nu$ just above $1-\theta_1$ by Selberg's theorem
(Lemma~\ref{lem:E} with $\theta_1\in(0,\frac12)$ in place of $8/25$). For $d=3,4,5$, as
$\kappa$ tends to one from below, the two strict margins are
available provided
\begin{equation}\label{eq:ABlimit}
           \frac2{d-1}<1-\theta_1<\frac{d-1}4 .
\end{equation}
For $d\ge6$, \eqref{eq:ABlimit} does not apply: since $D_x$ matches only two moments, the
Taylor term limits the saving to $(h/x)^2$ when $\kappa$ is near one.
For $d=4$, \eqref{eq:ABlimit} means $1/4<\theta_1<1/3$. Our value $0.32$ leaves
room for the small losses in Section~\ref{sec:fourier}. The sieve
estimate is essential here. A bound using only the weighted sum
\eqref{eq:wsum} near a single prime would require $\kappa<\theta_1$
(Section~\ref{sec:oneprime}).

For $d=3$ one need not take limits. In the range $m_3>0$,
$m_3=3\kappa-2<2\kappa-1$ whenever $\kappa<1$.
Even the ordinary estimate fails for every $\theta_1\ge0$.
This is a limitation of the absolute Fourier estimate, not a lower
bound for the degree of a counterexample.

For comparison, in degree five the same calculation works without
assuming the Riemann hypothesis. Take $\kappa=0.99$,
$\theta_1=0.48$ and $\theta_2=0.59$. Huxley's theorem \cite{Hu}
supplies the longer intervals. For the shorter ones, Bazzanella
\cite[Lemma~1]{Ba} shows, for fixed $H=Z^{0.48}$, that the $u\in[Z,2Z]$ with
$\psi(u+H)-\psi(u)<0.992H$ form a set of measure
$O_\varepsilon(Z^{3(1-0.48)/2+\varepsilon})=O(Z^{0.79})$. On a block $[Z,1.0005Z]$,
a window $(u,u+h]$ with $h=x^{0.48}$ and $u=x$ or $u=x+100h$ satisfies
$H\le h\le1.00025H$, and $(u',u'+H]\subset(u,u+h+1]$ for $u'\in[u,u+1]$. If the
window contains fewer than $0.99\,h/\log x$ primes, then, since the extra unit
contains at most one prime and the higher prime powers contribute
$O(\log^2Z)$, every such $u'$ has $\psi(u'+H)-\psi(u')<0.992H$. The covering
argument of Lemma~\ref{lem:E} then allows $\nu=0.79$ for both shorter windows,
both in measure and for the integers among them. With $m_5=1.95$ the
inequalities read
\begin{equation}
 0.98<1.95\cdot0.52=1.014,\qquad
 0.79<0.01+1.95\cdot0.41=0.8095.
\end{equation}
In each fixed dimension $d\ge6$, with the same parameters, the saving is
$(h/x)^2$, since $D_x$ matches mass and first moment, and the inequalities read
$0.98<2\cdot0.52=1.04$ and $0.79<0.01+2\cdot0.41=0.83$.

\clearpage
\begingroup\small\raggedright

\endgroup

\end{document}